\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,booktabs}
\usepackage[margin=1.06in,top=1.02in,bottom=1in,headheight=15pt,headsep=16pt,footskip=30pt]{geometry}
\usepackage{microtype,needspace,fancyhdr,titlesec,xcolor}
\usepackage[unicode,bookmarksopen=false]{hyperref}
\input{glyphtounicode}
\definecolor{ink}{HTML}{173954}
\definecolor{link}{HTML}{105F68}
\definecolor{slate}{HTML}{475D70}
\hypersetup{colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,
pdftitle={A proposed proof of the boundary Turán–Erőd conjecture for plane convex bodies},
pdfauthor={Joshua Wicoff},
pdfsubject={Glazyrina and Revesz, Conjecture 1: Turan type oscillation in boundary Lq},
pdfkeywords={polynomials, converse Markov inequality, boundary norms, convex domains}}
\fancypagestyle{first}{\fancyhead{}}

\titleformat{\section}{\color{ink}\Large\bfseries}{\thesection.}{0.48em}{}
\titleformat{\subsection}{\color{ink}\large\bfseries}{}{0pt}{}
\titlespacing*{\section}{0pt}{13pt plus 3pt}{6pt}
\titlespacing*{\subsection}{0pt}{10pt plus 1pt}{4pt}
\begin{document}
\thispagestyle{first}
\noindent{\sffamily\small\bfseries\color{link}APPROXIMATION THEORY \enspace / \enspace PROPOSED PROOF}\par
\vspace{4pt}
\noindent{\fontsize{19}{23}\selectfont\bfseries\color{ink}\raggedright
A proposed proof of the boundary Turán–Erőd\\
conjecture for plane convex bodies\par}
\vspace{6pt}
\noindent{\large\bfseries Joshua Wicoff}\quad
{\small\href{https://orcid.org/0009-0004-8884-2305}{ORCID 0009-0004-8884-2305}\enspace\textperiodcentered\enspace
\href{mailto:joshuawicoff@gmail.com}{joshuawicoff@gmail.com}}\par
\noindent{\color{link}\rule{\linewidth}{0.7pt}}\par

{\small\noindent\textbf{Abstract.} We propose a proof of Conjecture 1 of Glazyrina and Révész for every plane convex body \(K\) and every fixed \(0<q<\infty\). If a polynomial of degree \(n\) has all its zeros in \(K\), the boundary \(L^q\) norm of its derivative is at least \(c(K,q)n\) times that of the polynomial for all sufficiently large \(n\). The argument extends the polygon comparison to curved arcs by averaging logarithms over a projected interval at the radial scale. The constant may depend on the body and the exponent.\par}

\section*{The question and the proposed bound}
How slowly can a polynomial vary on the boundary of a convex body containing all its zeros? Glazyrina and Révész posed the general problem in [2] and proved the linear lower bound for every convex polygon in [1, Theorem 1]. For arbitrary plane convex bodies the earlier bound in [3] has order \(n/\log n\) for \(1\le q<\infty\). The examples of Glazyrina, Goryacheva and Révész [4] show that order \(n\) would be sharp for fixed \(K,q\).

\medskip\noindent\textbf{Proposed theorem.} Let \(K\) be a compact convex subset of the complex plane with nonempty interior. Write \(\Gamma\) for its boundary and \(d\ell\) for arc length. For each fixed \(0<q<\infty\) there are \(c(K,q)>0\) and \(n_0(K,q)\) such that every complex polynomial \(p\) of exact degree \(n\ge n_0\) with all its zeros in \(K\) satisfies
\[
\left(\int_\Gamma |p'|^q\,d\ell\right)^{1/q}\ge c(K,q)\, n\left(\int_\Gamma |p|^q\,d\ell\right)^{1/q}.
\]
We use the term norm also for the quasi-norm when \(q<1\). This is Conjecture 1 of [1, \S5]. We do not claim the absolute width and diameter estimate in Conjecture 2.

The one-sided derivative estimate and tilted comparison in [1, Lemmas 5 and 6] motivate our approach. See also [3, Lemma 4]. We use a projected average of logarithms with a strict distance margin that persists on curved arcs. This permits direct comparison across a corner without a lower bound on adjacent edge lengths.

\medskip\noindent\textbf{Methodology.} Joshua Wicoff directed the research. OpenAI's ChatGPT and Codex agents identified the problem, searched the literature, generated the proposed proof, wrote and typeset the paper, and conducted internal AI checks. No human proof verification, formal verification or priority is claimed.

\needspace{5\baselineskip}\section{A comparison along a projected interval}
Scale \(K\) to diameter \(1\) and make \(p\) monic. Similarities only change the derivative ratio by a fixed scale factor. List its zeros with multiplicity. Fix \(x\) on \(\Gamma \) with \(p(x)\ne 0\). Take an orthonormal frame \(E,N\) where \(N\) is an inward unit support normal, so \((z-x)\cdot N\ge 0\) for \(z\) in \(K\). Either orientation is allowed.

Let \(0<s\le 1\). Use coordinates in this frame divided by \(s\), with origin \(x\). Write \(Z=(U,V)\) for a zero in these coordinates and \(r=|Z|\), so \(V\ge 0\) and \(0<r\le 1/s\). Let \(y(t)\) be a continuous comparison curve with coordinates \(B(t)\) on an interval \(I\) of length \(L>0\). Suppose \(|B|\le M\) with \(M\ge 1\) and for some fixed unit vector the projection of \(B(t)\) equals \(t\) plus a constant. Assume for each zero and all \(t\), with common \(a,b>0\),
\[
\Delta=|Z-B(t)|^2-r^2\ \ge\ a(1+r)-bV.\tag{1}
\]
With the uniform average on \(I\) denoted by \(A\), there exist \(c,C>0\) depending only on \(a,b,M,L\) such that
\[
 A\log\frac{|Z-B(t)|}{r}\ \ge\ cs-C\frac{V}{r^2}.\tag{2}
\]
Indeed, take \(c=\log (1+a/2)/2\). If \(bV\le a(1+r)/2\), then \(\Delta /r^2\ge a/(2r)\ge as/2\). Half the logarithm of \(1+\Delta /r^2\) is at least \(cs\) by concavity. Otherwise \(V/r^2\ge \kappa /r\) for \(\kappa =a/(2b)\). For \(r>2M\) the log ratio is at least \(\log (1-M/r)\ge -2M/r\). As \(s\le 1/r\), it suffices that \(C\kappa \ge 2M+c\).

For \(r\le 2M\) in the latter case, projection gives \(|Z-B(t)|\ge |t-\lambda |\) for a real \(\lambda \). The average of \(\log |t-\lambda |\) is minimized at the midpoint, as follows by integrating on the two sides of \(\lambda \), and its minimum is \(\log (L/2)-1\). Thus the left side of (2) is at least \(\log (L/(4M))-1\). Since \(V/r^2\ge \kappa /(2M)\), one may increase \(C\) until \(C\kappa /(2M)\ge c+1+|\log (L/(4M))|\). This also proves integrability for a zero on the comparison curve.

Summing (2) gives
\[
 A\log |p(y(t))|\ \ge\ \log |p(x)|+cns-Cs\,|p'(x)/p(x)|.\tag{3}
\]
Indeed the inward component of \(-\nabla \log |p(x)|\) equals the sum of \(V/(sr^2)\) and the gradient norm equals \(|p'(x)/p(x)|\). All components in this sum are nonnegative. In particular, wherever \(|p'(x)|<cn|p(x)|/(2C)\), Jensen's inequality for the exponential gives
\[
 |p(x)|^q\le A|p(y(t))|^q\qquad(q>0).\tag{4}
\]
At a zero of \(p\) the desired pointwise derivative lower bound is automatic.

\needspace{5\baselineskip}\section{Boundary geometry}
At \(v\) on \(\Gamma \) the closure of the cone of rays from \(v\) through \(K\) is a sector of opening \(0<\alpha \le \pi \). Nonempty interior gives positive angle and a support line gives the upper bound. Every direction strictly inside the sector goes into the interior for a short distance. Choose two points of \(K\) whose rays bracket that direction and use the triangle with vertex \(v\). In particular, points approaching \(v\) with limiting direction strictly inside the sector are eventually interior.

In angular coordinates from \(0\) to \(\alpha \) in this sector, the inward support normals run from \(\alpha -\pi /2\) to \(\pi /2\). The interiors of these normal intervals for distinct vertices are disjoint on the unit circle. An interior normal has strictly positive scalar product with every nonzero vector from \(v\) into \(K\), hence a unique support point. There are therefore at most four points with \(\alpha \le \pi /2\). Call these corners for the rest of the proof.

On any compact boundary subset missing those corners there exists a common \(s_0>0\), with \(2s_0\le 1\), such that \(x+2s_0N\) belongs to \(K\) for every inward support normal there. Indeed \(\alpha >\pi /2\) puts every such normal strictly inside the sector. Some positive step lands in the interior and still works for nearby pairs \((x,N)\). The support condition is closed, so these pairs form a compact set. Take a finite subcover and shorten the steps using convexity.

Fix one corner, translated to \(0\). Write \(e_1,e_2\) for its two unit rays and \(m_i\) for the unit perpendicular to \(e_i\) pointing into the sector. Near \(0\) the two boundary arcs have the form
\[
 x_i(u)=u e_i+f_i(u)m_i,\qquad 0\le u\le R,\qquad f_i(0)=0,\quad f_i(u)\ge0,\quad f_i(u)=o(u).\tag{5}
\]
To see this, minimize the \(m_i\)-coordinate in each slice of \(K\) with projection \(u\) onto \(e_i\). All projections are nonnegative because \(\alpha \le \pi /2\). Convexity gives a convex lower function, and rays approaching \(e_i\) give values with \(f_i(u)/u\) arbitrarily small. This ratio is nondecreasing, so its limit at zero is zero. For \(u>0\) small, every subgradient of this convex function on the full projection interval lies between \(0\) and \(f_i(2u)/u\), hence tends uniformly to zero. These graphs are Lipschitz with arc element between \(du\) and \(2du\) after decreasing \(R\).

The graphs cover a relative neighborhood of the corner. Otherwise a sequence of omitted boundary points tending to \(0\) would have a subsequence tending in direction to a sector ray, by the triangle observation. With that ray as axis, the heights are \(o(u)\). Scaling a fixed interior point toward \(0\) to the same projection \(u\) gives an interior point of height a fixed positive multiple of \(u\). Every point strictly between the lower graph and that interior point is interior, a contradiction.

\needspace{5\baselineskip}\section{The transfer between the two arcs}
Start at \(x=x_i(u)\) with \(u\) positive and small. Let \(j\) be the other index. Choose a supporting slope of \(f_i\) at \(u\). Use the unit direction \(E\) of the supporting line in the direction of increasing projection with that slope, and its inward normal \(N\). This is a support of \(K\) because the slope supports the lower function on the whole projection interval. The slope estimate in (5) ensures \(E\) lies in the sector and tends to \(e_i\), and \(N\) tends to \(m_i\). Use the radial scale \(s=|x|\), so \(u\le s\le 2u\). For every zero \(z\) we have \(z\cdot E\ge 0\) because the sector has opening at most \(\pi /2\). Hence \(U=(z-x)\cdot E/s\ge -1\) exactly.

Compare with \(y(t)=x_j(st)\). The projection of \(B=(y-x)/s\) on \(e_j\) is exactly \(t-x\cdot e_j/s\). In the \(E,N\) frame write \(B=(-H,Y)\). Uniformly for \(t\) on a fixed compact positive interval, (5) yields
\[
 (H,Y)\longrightarrow (1-t\cos\alpha,\ t\sin\alpha)\quad\text{as }u\downarrow0.
\]
At \(t_*=2/(1+\cos \alpha )\) the limits are \(H_*=\tan ^2(\alpha /2)>0\) and \(Y_*=2\tan (\alpha /2)\). The limiting value of \(H^2+Y^2-2H\) is \(H_*^2+2H_*>0\). In particular it is \(3\) at a right angle. Fix a closed interval \(I=[A_0,A_1]\) around \(t_*\) with \(0<A_0<A_1\). By taking \(I\) short enough and then \(u\) small enough, we have uniformly in both orientations
\[
 H\ge h>0,\qquad H^2+Y^2-2H\ge\delta>0,\qquad |B|\le M.
\]
Now \(\Delta \ge \delta +2h(U+1)-2MV\). Since \(1+r\le 2+(U+1)+V\) for \(U\ge -1\), (1) holds with \(a=\min (\delta /2,2h)\), \(b=2M+a\). Thus (4) applies whenever the derivative at \(x\) is small in the stated sense. All constants here are independent of \(u\), \(n\) and \(p\).

\needspace{5\baselineskip}\section{A side with a large derivative and the integral estimate}
Shrink \(R\) so both graph arcs lie inside the ball of radius \(\rho =1/64\) about the vertex. If at least \(n/2\) zeros lie in the closed ball, then on either arc \(|p|\le (2\rho )^{n/2}\) because the remaining factors are at most \(1\). Writing \(S=\max _{K}|p|\), one has \(S\ge 4^{-n}\). Indeed on a diameter \([a_0,b_0]\), the coefficient of frequency \(n\) in \(p((a_0+b_0)/2+((b_0-a_0)/2)\cos (\theta ))\) has magnitude \(4^{-n}\). Consequently \(|p|\le 2^{-n/2}S\) throughout these arcs.

Otherwise at least \(n/4\) zeros are outside the ball in one angular half of the sector. Their distance from the limiting support line of the opposite arc is at least \(D=\rho \sin (\alpha /2)\). Uniform convergence of the support normals in (5), together with \(|z|\le 1\) and \(x\to 0\), makes \((z-x)\cdot N\ge D/2\) on that entire opposite arc after shrinking \(R\) in advance, for either possible choice. Indeed the change from \(z\cdot m_j\) is bounded by \(|N-m_j|+|x|\) on that arc, denoted by \(j\). All other zeros contribute nonnegatively. Since \(|z-x|\le 1\), the normal component formula from \S1 gives
\[
 |p'(x)|\ge (D/8)n|p(x)|\qquad (x\text{ on arc }j,\ 0<u\le R).\tag{6}
\]
Choose \(\varepsilon >0\) small enough for \S3 in both directions, \(\varepsilon \le R\) and \(2A_1\varepsilon \le R\). On the other arc \(i\) for \(0<u\le \varepsilon \) either \(|p'|\ge \tau n|p|\), with \(\tau =c/(2C)\) from \S3, or by (4), with \(L=A_1-A_0\),
\[
 |p(x_i(u))|^q\le \frac1{Ls}\int_{A_0s}^{A_1s}|p(x_j(v))|^q\,dv\le \frac1{Lu}\int_{A_0u}^{2A_1u}|p(x_j(v))|^q\,dv.
\]
Integrate over the latter set using \(d\ell \le 2du\) and enlarge the nonnegative right side to all \(0<u\le \varepsilon \). For fixed \(v>0\), the admissible \(u\) lie between \(v/(2A_1)\) and \(v/A_0\). Tonelli therefore bounds this part by
\[
 \frac{2\log(2A_1/A_0)}{L}\int_0^R |p(x_j(v))|^q\,dv.
\]
Use \(dv\le d\ell \) and (6). The large-derivative part on \(i\) and the inner part on \(j\) are bounded directly. Thus in this second case the integral of \(|p|^q\) on both inner arcs is at most a constant times \(n^{-q}\) times the integral of \(|p'|^q\) over \(\Gamma \). The neighborhood and constants were chosen before \(p\), even though which arc serves as \(j\) may depend on \(p\).

\needspace{5\baselineskip}\section{Rest of the boundary and absorption}
Take at each corner a relatively open neighborhood covered by its two inner arcs and the vertex. The remaining closed set is compact and has the common normal step of \S2 if nonempty. In \S1 take \(s=s_0\) and \(y(t)=x+s_0tN\) for \(1\le t\le 2\), all in \(K\). Here \(B=(0,t)\) and \(\Delta =t^2-2tV\ge 1-4V\). Thus (1) holds with \(a=1/(1+1/s_0)\), \(b=4\) since \(r\le 1/s_0\). Equation (3) and \(|p(y)|\le S\) show that either \(|p'|\ge cn|p|/(2C)\) or \(|p(x)|\le S\exp (-cns_0/2)\), using these new constants.

Summing the estimates over finitely many neighborhoods and the remainder gives constants \(B_0,B_1,\eta >0\) depending only on \(K\) and \(q\) with
\[
 \int_\Gamma |p|^q\,d\ell\le B_0 n^{-q}\int_\Gamma |p'|^q\,d\ell+B_1 e^{-\eta n} S^q.\tag{7}
\]
The boundary has finite length, for instance by summing the total variations of its two coordinates along the convex curve. Single vertices have length zero. Only nonnegative integrals have been added, including for \(q<1\).

For completeness, for any \(x\) in \(K\) choose \(y\) in \(K\) at distance at least \(1/2\) using a diameter endpoint. Set \(F(\theta )=p((x+y)/2+((x-y)/2)\cos (\theta ))\). Each Fourier coefficient has modulus at most \(S\) and the frequencies have absolute value at most \(n\). Thus \(|F''(0)|\le 2n^3S\). On the other hand \(|F''(0)|=|x-y||p'(x)|/2\), so \(|p'(x)|\le 8n^3S\). By the maximum modulus principle \(S\) occurs on \(\Gamma \). On a boundary subarc of length \(1/(16n^3)\) starting there we have \(|p|\ge S/2\), by the segment derivative bound and convexity. The two boundary routes between diameter endpoints each have length at least \(1\). Hence
\[
 \int_\Gamma |p|^q\,d\ell\ge \frac{S^q}{16\,2^q n^3}.
\]
The last term in (7) is at most half the left side for all sufficiently large \(n\). Absorbing it proves the proposed inequality with constant \((2B_0)^{-1/q}\) at diameter \(1\), divided by the original diameter on rescaling.

\end{document}